\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.02in,top=.98in,bottom=.95in,headheight=16pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={A relative Grothendieck–André period theorem for arbitrary mixed Nori motives},
pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
pdfsubject={Relative numerical periods over ordinary and iterated period fields}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[prop]{Remark}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{green}#1}\enspace}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}\newcommand{\G}{\mathbb G}\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}\newcommand{\OO}{\mathcal O}
\newcommand{\T}{\mathcal T}

\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ttg}[1]{\langle #1\rangle^{\otimes}}

\newcommand{\OAI}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\ZP}{\OAI/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026}
\newcommand{\leanurl}{\OAI/lean/OAI/NumberTheory/Transcendence}

\newcommand{\orbiturl}{\OAI/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026}

\newcommand{\hmsurl}{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-errata}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Lie}{Lie}\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Der}{Der}

\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\newcommand{\F}{\mathcal P}

\newcommand{\M}{\mathcal M}

\newcommand{\fn}{\mathfrak n}
\newcommand{\Qb}{\overline{\mathbb Q}}

\DeclareMathOperator{\acl}{acl}

\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Sym}{Sym}

\title{\vspace{-1.7em}\bfseries\color{ink}A relative Grothendieck–André period theorem\\[2pt]for arbitrary mixed Nori motives}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier\newline
\texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assuming Theorem 7.6(ii) of OpenAI's preprint on effective
Zilber–Pink for mixed Shimura varieties, we prove a relative
numerical period theorem for arbitrary mixed Nori motives.
After adjoining all ordinary periods over the algebraic numbers,
the field of definition and the entries of the period matrix
together contribute at least the dimension of geometric monodromy
to the transcendence degree. Equality holds when the field of
definition lies in the algebraic closure of the field of ordinary
periods. We extend this result to iterated fields of periods and
give an exact differential formula. We also reduce the generalized
Grothendieck–André inequality over arbitrary subfields of the complex
numbers to the absolute period conjecture over the rationals.
For a quintic threefold with coefficients given by logarithms of
primes, the middle period matrix has transcendence degree 20,910
over the field of ordinary periods.
\end{abstract}

\noindent
Let $k=\Qb\subset\C$. Denote by $\F_1$ the algebraic closure in $\C$
of the field of ordinary periods. Let $K/k$ be finitely generated
in $\C$, and $M$ a rational mixed Nori motive over $K$. Write $P_M$
for a full comparison matrix. Let $N_{K/k}(M)$ be the algebraic
monodromy group on a smooth model of $K/k$. Our main result gives
\[
 \boxed{\displaystyle
 \trdeg_{\F_1}\F_1 K(P_M)\ \ge\ \dim N_{K/k}(M).}
\]
Here the parameters in $K$ count together with the periods. Fixing
the constant periods removes the need to determine the motivic
group of an arbitrary constant motive. The result applies to mixed
motives of unrestricted dimension and weight.

\medskip
\noindent
The absolute period conjecture over the rationals remains open in
this work. The comparison input is used for ordinary cohomology of
smooth affine families in arbitrary dimension. All new arithmetic
conclusions in this paper are subject to that input.

\newpage
\section{The numerical assertions}\label{sec:intro}
For $F\subseteq\C$ algebraically closed define
\[
 F^+=\acl_{\C} F(P_U:U\in\M(F)),\qquad
 \F_0=k,\qquad \F_{j+1}=\F_j^+,\qquad
 \F_\infty=\bigcup_{j\ge0}\F_j .
\]
Here $\M(F)$ is the rational Tannakian category of Nori mixed motives
for the displayed embedding. A period matrix is written in a rational
Betti basis and a de~Rham basis over the field of definition. Either
direction of comparison gives the same field. In particular $\F_1$
agrees with the definition using the fraction field of the usual
period ring \cite[Definition~11.3.1 and \S13.1]{HMS}. Every construction uses finite data.
Consequently $\F_\infty^+=\F_\infty$. Throughout, $F$ ranges over
$\F_j$ with $j=0,1,\ldots,\infty$ unless stated otherwise.

Let $F\subseteq K\subseteq\C$ with $K/F$ finitely generated. Write
$G_K$ for the full motivic group, $G_K(M)$ for its image on $M$ and
\[
 N_{K/F}(M)=\operatorname{im}\big(\ker(G_K\longrightarrow G_F)
                   \longrightarrow G_K(M)\big).
\]
These are algebraic images. The fixed-part theorem identifies $N_{K/F}(M)$
with geometric monodromy \cite[Theorem~4.16 and Corollary~4.17]{BT}.
More precisely, use the exact sequence of Theorem~4.16 with
their $k_0=F$ and $k=K$ and take the image on $M$. This works for
any such $F$ before the restriction to complex function fields in
\S4.6 there. Definition~4.7 associates an arc point to the given
embedding. See also \cite{Most}.

\begin{theorem}[Relative numerical periods]\label{thm:relative}
Assume the comparison input of \S\ref{sec:pg}. For every $M\in\M(K)$,
\begin{equation}\label{eq:relative}
 \dim N_{K/F}(M)\ \le\ \trdeg_{F^+}F^+K(P_M)
 \ \le\ \dim N_{K/F}(M)+\trdeg_{F^+}F^+K .
\end{equation}
In particular, if $K\subseteq F^+$ the middle term equals
$\dim N_{K/F}(M)$. In that case the comparison point is generic on
its component of the period torsor with constants fixed. When
$N_{K/F}(M)$ is connected this is the entire relative torsor.
\end{theorem}

The component qualification matters for algebraic covers of a parameter
space. For general $K$ the assertion implies a lower bound over the
compositum $F^+K$ only after subtracting $\trdeg_{F^+}F^+K$.
For example, if $u$ is a logarithm of $y$ and $K$ already contains
both $y$ and $u$, the Kummer period contributes nothing further over $K$.

\newpage
\subsection*{Consequences and proof strategy}
The constant objects of $\ttg{M}$ form the category of representations
of $G_K(M)/N_{K/F}(M)$. Choose one faithful representation of this
quotient and write $C_M$ for the corresponding object over $F$.
We justify this choice in \S\ref{sec:down}.

\begin{theorem}[Reduction to constants]\label{thm:absolute}
Under the same input, for $K/k$ finitely generated and $M\in\M(K)$,
\[
 \trdeg_{\Q} K(P_M)\ \ge\
 \dim N_{K/k}(M)+\trdeg_{\Q} k(P_{C_M}).
\]
Thus the generalized numerical inequality for all mixed Nori motives
over all subfields of $\C$ is equivalent, under the input, to the
period dimension equality for all mixed Nori motives over $k$.
For any individual $M$ the equality for its constant quotient suffices.
\end{theorem}

This is a reduction of the numerical conjecture in
\cite[Conjecture~21 and Remark~24]{Ayoub} and \cite[letter, p.~26]{Letter}.
In particular the result for $1$-motives \cite{LL} applies whenever the
constant quotient is generated by $1$-motives. The varying motive may
lie outside that category, as in \S\ref{sec:quintic}.
The geometric period theorem of Bakker and Tsimerman
\cite[Theorem~1.1]{BT} concerns functions. Here the period entries are
actual complex numbers at the chosen embedding.

Corollary~\ref{cor:bracket} gives a rank test for individual
periods in the presence of additional mixed motives. Propositions~\ref{prop:eq}
and \ref{prop:proj} give the exact differential form and a second
proof of the lower bound. Proposition~\ref{prop:quintic} gives the
quintic example.

\lead{Strategy.} The first step strengthens the pointwise argument of \cite[Prop.~4.1]{LL}.
A single rational line detects a failure to contain the \emph{generic}
Mumford--Tate group. Algebraic points on its Hodge locus then contradict
genericity over $k$. The second step uses simultaneous comparisons to
impose the vanishing of derivations on larger coefficient fields. The
descent to arbitrary mixed motives uses only a bound on the dimension
of a fiber of period torsors. In particular, it does not identify a
general motivic Galois group with a Mumford--Tate group.

\lead{Relation to earlier work.}
The argument of \cite[\S2]{Multi} for several elliptic curves and
its version for $1$-motives in \cite[\S4]{LL} gave an inclusion
for the group at the selected fiber. Here the generic group is
essential. The extra step uses algebraic points on the low loci
and algebraicity of the mixed Hodge locus. The arithmetic input
is the written comparison theorem \cite{O}, with its
submersion and its representative on the graph. The construction of
the relative group and its monodromy description are due to the
works cited in \cite[\S4.5]{BT}. For a different approach to relative
transcendence statements over ordinary periods see \cite[\S8]{Rel}.

\newpage
\section{Geometric systems and the comparison input}\label{sec:pg}
Use a finite sum of $H^r(A/S)(i)$, where each $A\to S$ is smooth
affine of relative dimension $r$, with a relative smooth projective
compactification and relative simple normal crossings boundary. The
integers $r,i$ may vary. The base $S/k$ is smooth, affine and integral.
We may shrink about a $k$-generic complex point. Include a separate
Tate line. These are generators with the unit anchor on a point in
\cite[Definitions~6.4--6.7]{O}. Constant systems are allowed.

\lead{Realizations.}
The relative compactification gives local topological trivializations
of the pair by lifting vector fields tangent to the strata. Use the
Betti lattice modulo torsion. The mixed Hodge module direct image
on a smooth open gives an admissible variation with polarizable
weight gradeds and quasi-unipotent monodromy at infinity
\cite[Theorem~3.27 and \S4]{Saito}. The relative logarithmic complex
gives the filtered algebraic de~Rham bundles over $k$ after shrinking
\cite[\S3]{DH}. The Gauss--Manin connection is algebraic, regular singular
and horizontal for comparison \cite{KO,DE}. Descending the finite
data to a number field, comparison with \'etale cohomology gives the
matching lisse dyadic system on an open \cite[Expos\'e~XVI]{SGA4}. These are the
ordinary-coefficient cases of \cite[Prop.~10.1]{O}.

Take a connected finite \'etale level cover trivializing the lattice
modulo $4$, as in \cite[\S6.2]{O}, and lift the complex point.
The cover is defined over $k$, and the lift is generic on it.
A finite cover changes no monodromy Lie algebra. Indeed restricting
to a finite-index subgroup changes the algebraic closure by at most
finite index. We use the corresponding flat marking, an algebraic
de~Rham frame over $k$ and an interior sector about the point.
One can shrink the chart using algebraic centers and radii and
continue the marking on a slightly larger chart.

Write $B$ for the rational Betti space and $c(y)$ for Betti-to-de~Rham
comparison. With $\sigma$ an independent block frame, set
\[
 p=(x,c(x)),\qquad
 \Phi(y,\sigma)=c(y)^{-1}\sigma,\qquad
 \Omega=\Phi^{-1}d\Phi=\sigma^{-1}\nabla\sigma .
\]
This form is algebraic over $k$. Include inverse matrices as coordinates.
For a field derivation $D$ of $\C$ killing $k$ write
\begin{equation}\label{eq:discrep}
 \Delta_x(D)=c(x)^{-1}\big(D(c(x))-dc_x(Dx)\big)=\Omega_p(Dp).
\end{equation}
The first derivative acts on complex numbers and the second is analytic.
A rational change of Betti basis conjugates $\Delta$. A de~Rham change
over the function field leaves it unchanged by the chain rule.

\newpage
\subsection*{Precise use of OpenAI's theorem}
We assume \href{\ZP/build/main.tex\#L2792-L2862}{Theorem~7.6(ii)}
of \cite{O} in the ordinary ultrapower, with $g=0$ and the systems
above. In particular the family dimensions here are unrestricted.
We recall the conventions in \cite[\S\S7.1, 7.4--7.6]{O} to specify
the passage back to an ordinary point.

Take a countably saturated ultrapower over the positive integers and
a positive infinite scale $u$. A subpower bound is at most $u^\epsilon$
for each positive standard rational $\epsilon$. Low polynomial lists
have subpower bounds for length, degree, logarithmic height and degree
of a common number field. In particular fixed finite lists over $k$
are low. A scalar is moderate if its positive logarithm of absolute
value is subpower, with zero included. A negligible scalar is zero
or has nonmoderate inverse. Residues are taken modulo negligible
elements. A tuple has gap if every low polynomial taking a negligible
value on it vanishes there.

The constant tuple $p$ is moderate. Denote the residue low loci of $p$
and $x$ by $Y_0=[Y_i]$ and $X_0=[X_i]$. The input supplies a
representative $a=[a_i]$ of its residue with gap \emph{on the graph}
in the continued marking and
\begin{equation}\label{eq:star}
 {}^*\Omega_a(T_a Y_0)=[\Lie(M_{X_i})_{\C}].
\end{equation}
Here $M_{X_i}$ is the generic Mumford--Tate group on the marked smooth
locus of the base variety $X_i$. In general $M_Z$ denotes the group
at a very general point of $Z$, in the common flat marking, for the
restricted variation on the smooth locus. The low loci are internal irreducible
varieties defined componentwise over $k$. By
\cite[Lemmas~7.2--7.5]{O}, $Y_0$ is the exact low locus of $a$.
The base of $a$ inherits gap, lies on its exact low locus $X_0$ and
is smooth there by exact low genericity. All these assertions concern
the specified representative. We do not assert gap for $p$.

\begin{lemma}\label{lem:closure}
Let $W$ be a smooth $k$-open of the ordinary $k$-Zariski locus of $p$
containing $p$ and put $E=\Omega_p(T_p W_{\C})$. There are smooth
marked points $x_i$ arbitrarily close to $x$ on irreducible varieties
$X_i\subset S$ defined over $k$ such that
$\Lie(M_{X_i})_\C\subseteq E$.
\end{lemma}
\begin{proof}
The rank of $\Omega|_{TW}$ is maximal at $p$ by algebraicity and
genericity, so locally constant. Use a single analytic constant-rank
chart for $\Phi|_W$. Along its local fiber $L$ over the identity
the differential images are all the tangent space to the same image
germ at the identity. Thus $\Omega_b(T_b W_\C)=E$ for $b\in L$.

The fixed equations of the closure of $W$ vanish at $a$ by gap and
hence on $Y_0$ by exact low genericity. The open conditions persist
at $a$ since it is infinitesimally close to $p$. Therefore $a\in{}^*L$
and locally $Y_0\subseteq{}^*W$. Equation~\eqref{eq:star} gives
$[\Lie(M_{X_i})_\C]\subseteq{}^*E$. Read this internal inclusion
componentwise in any standard neighborhood. This proves the lemma
without transferring the external gap predicate.
\end{proof}

\section{From the low loci to the generic group}\label{sec:generic}
\begin{prop}\label{prop:generic}
For a $k$-generic $x$ on $S$, in the chosen marking,
\[
 \Lie(M_S)_\C\ \subseteq\
 E=\Delta_x\big(\Der_k(\C,\C)\big).
\]
In particular $E$ contains the Lie algebra of geometric monodromy.
\end{prop}
\begin{proof}
Since $k(W)$ embeds in $\C$ by evaluation at $p$, a tangent vector
there is a derivation $k(W)\to\C$ over $k$. It extends to $\C$ by a
transcendence basis and separability, proving the displayed equality
with $E$. For the last assertion use \cite[Lemma~6.3]{O}. We prove the inclusion.

\lead{One subgroup for all the low loci.}
Let $R=E\cap\End_{\Q}(B)$. For $u\in R$ solve
$\Omega(X)=u$ over $k(W)$ for a rational vector field $X$ on $W$.
This linear system is solvable after the embedding into $\C$, hence
already over $k(W)$ by equality of ranks. The vector field is regular at $p$ since all nonempty
$k$-opens of $W$ contain it. For $u,v$ and corresponding $X,Y$, the
Maurer--Cartan identity gives
$\Omega([X,Y])=[u,v]$. Thus $R$ is a rational Lie algebra. This
does not require bracket closure for the whole space $E$.

Choose a connected rational algebraic subgroup $H\subseteq\GL(B)$
of maximal dimension among those with Lie algebra contained in $R$.
Every such subgroup normalizes $R$. Indeed $R$ lies in the Lie
algebra of its stabilizer under conjugation. Intersection with this
stabilizer therefore preserves the subgroup's Lie algebra, hence the
group by smoothness in characteristic zero and connectedness.

For any other candidate $J$, the closures of $(HJ)^d$ stabilize by
irreducibility and dimension and give the connected group generated
by $H,J$. A product map is dominant and generically submersive in
characteristic zero. Right translating its differential gives sums
of conjugates of $\Lie H,\Lie J$ by products of elements normalizing
$R$. Hence the generated group still qualifies and $J\subseteq H$.
In particular, all the connected rational groups $M_{X_i}$ from
Lemma~\ref{lem:closure} lie in $H$.

\lead{One line on the marked chart.}
Chevalley's theorem \cite[Theorem~4.27]{Milne} makes $H$ the
stabilizer of a rational line $\ell$ in a finite-dimensional rational
representation of $\GL(B)$. Embed the representation in a sum of
mixed tensor powers of $B$ using complete reducibility and
\cite[Prop.~2.20]{DM}. On a simply connected chart at $x$ the line
is fixed in flat coordinates. At very general points of each local
smooth branch of $X_i$ with the chosen marking, $\ell$ is a sub-mixed
Hodge structure by Tannakian duality.

The least $w$ with $\ell\subset W_w$ is constant on this chart. A
rational Hodge line is pure of type $(r,r)$, so $w=2r$. After a Tate
twist by $r$, take a nonzero integral generator $v$ of the twisted
line, clearing denominators in a stable lattice. The condition that
$v$ be Hodge is $v\in W_0\cap F^0$. It is closed analytic on the
chart. It holds on the marked branches by closure. Consequently
there are $k$-points tending to $x$ on which the \emph{same} $v$ is
Hodge. Indeed the smooth locus of each $X_i$ has analytically dense
$k$-points by \'etale coordinates over the dense algebraically closed
field $k$. Choose such points arbitrarily close to the chosen $x_i$.

\lead{Why the line persists generically.}
Shrink about $x$ in the sheet of the \'etale space of the integral
local system specified by $v$. By continuity $v$ is Hodge at $x$.
The Hodge locus on that sheet has finitely many local irreducible
components at the point. By Brosnan--Pearlstein--Schnell
\cite[Theorem~1 and Corollary~2]{BPS}, each is contained in a global
irreducible component with algebraic image in $S_\C$ and finite
projection. To see the dimension assertion, take a smooth projective
compactification and use their finite proper analytic extension.
The image is algebraic by Chow's theorem and has the dimension of the
component. Locally the ambient sheet maps isomorphically to the base.
A full-dimensional component through the point therefore makes $v$
Hodge on an open neighborhood. Here one may take irreducible
components of the finite extension through the point. Its restriction
over $S$ agrees locally with the Hodge locus in that sheet.

Otherwise, all the nearby $k$-points just obtained lie in a finite
union of proper closed complex algebraic subsets of $S_\C$.
Choose a nonzero regular function on the affine $S_\C$ vanishing on
that union. Write it as $\sum b_j f_j$, with $b_j\in\C$ linearly
independent over $k$ and $f_j\in k[S]$. Each $f_j$ vanishes at all
these $k$-points, hence at $x$ by continuity. This contradicts
$k$-genericity since some $f_j\ne0$. Thus $v$ is Hodge on an open
set. A very general point in it gives $M_S\subseteq H$, and
$\Lie H_\C\subseteq E$ by construction.
\end{proof}

\begin{rem}
The proof of \cite[Proposition~4.1]{LL} used the limit of fiber groups to reach $M_x$.
The extra argument retains the generic groups of the low loci, which
are defined using varieties over $k$. We need no theorem that all
Hodge loci are defined over $k$, and we do not assume $M_x=M_S$.
\end{rem}

\section{Generators for arbitrary mixed motives}\label{sec:susp}
\begin{lemma}\label{lem:generate}
Over any subfield $L\subseteq\C$ of characteristic zero, every rational
Nori motive belongs to the tensor category generated by finitely
many $H^r(A)(i)$ with $A/L$ smooth affine of dimension $r$ and a Tate
line. One may take a subquotient of a finite sum with twists.
\end{lemma}
\begin{proof}
By \cite[Corollary~9.2.25 and Theorem~9.3.4]{HMS}, after allowing
twists it suffices to treat $H^h(X,D)$ with $X$ smooth affine and $D$
a normal crossings divisor. Choose the resolution in that corollary
to have simple normal crossings, using embedded resolution in
characteristic zero before pulling back by the affine bundle.
Thus write $D=\bigcup_{i=1}^c D_i$ with smooth divisors intersecting
transversely. This permits nonprincipal $D_i$ and disconnected smooth
components. We may separate the dimensions of $X$.

We adapt the simultaneous suspension in \cite[Lemma~3.2]{Goel}
to nonprincipal divisors, using the line bundles of
\cite[Lemma~8.1]{Orbit}. For the affine modification in the single
principal case see \cite[Lemma~4.1 and Proposition~4.1]{KZ}.
Let $s_i$ be the canonical section of
$\OO_X(D_i)$. Over $X$ take the variety $Z$ with equations
\[
 u_i v_i=s_i,\qquad
 u_i\in\A^1,\quad v_i\in\OO_X(D_i),\quad 1\le i\le c .
\]
It is affine, and smooth of dimension $\dim X+c$. Indeed, the
Jacobian rows with $u_i=v_i=0$ are independent by transversality.
All remaining rows have a nonzero derivative in a separate fiber
variable. Denote the projection by $f$, put $Z_D=f^{-1}(D)$, and
let $Z^\circ$ be the locus with all $u_i\ne0$.
There are commuting retractions $\tau_i$ replacing $(u_i,v_i)$
by $(1,s_i)$. Put $\epsilon=\prod_i(1-\tau_i^*)$.

We claim the following two projected arrows are isomorphisms.
\[
 \epsilon H^*(Z)
 \ \longleftarrow\ \epsilon H^*(Z,Z_D)
 \ \longrightarrow\ \epsilon H^*(Z^\circ,Z^\circ\cap Z_D).
\]
For the first arrow, cover $Z_D$ by the closed inverse images of the
$D_i$. On a nonempty intersection indexed by $I$ take $i\in I$.
The $i$th factor $u_iv_i=0$ contracts to $(0,0)$ by scaling both
variables and then moves to $(1,0)$. This works globally in the
line bundle and gives a homotopy from the identity to $\tau_i$ there.
The projector kills the cohomology of each intersection, hence that
of the union by the closed-cover spectral sequence.

For the second arrow, compare the direct images on $X$ of the two
relative cohomology complexes, using ordinary derived direct image.
They agree off $D$. At a point of $D$, take a small analytic polydisk
in which all vanishing $s_i$ are distinct coordinate functions after
trivialization. Scale these base coordinates by $t^2$ as $t$ goes
from $1$ to $0$. On the full inverse image scale the corresponding
$u_i,v_i$ by $t$. For the other indices keep $u_i$ fixed and solve
for $v_i$. On the open inverse image keep \emph{every} $u_i$ fixed
and solve for $v_i$. Both homotopies preserve the respective pairs
and finish in their boundaries. The two relative groups vanish over
each such polydisk, so the stalks along $D$ vanish. This proves the
second isomorphism even before applying $\epsilon$.

The open pair is $(X,D)\times\G_m^c$. Under K\"unneth the projector
selects $H^1$ on each torus factor. Consequently
\begin{equation}\label{eq:susp}
 H^h(X,D)(-c)\ \simeq\ \epsilon H^{h+c}(Z).
\end{equation}
The arrows come from algebraic maps of pairs, the projector is
algebraic and the last identification uses exterior products. Thus
they are motivic arrows, and the rational Betti calculation suffices
by faithfulness and exactness. This also covers $c=0$.

For $m=h+c$, if $\dim Z>m$ take consecutive general affine hyperplane
sections down to dimension $m$. The restriction in degree $m$ is
injective by affine weak Lefschetz \cite[Theorem~1.1.3(ii)]{HL}.
Each choice can be made over $L$ since the required open conditions
are nonempty and $L$ is infinite. Above the affine dimension the
cohomology vanishes. All restrictions are motivic. Undoing the twist
gives the required generators.
\end{proof}

\lead{Spreading.}
A finite system of these generators over $L\supseteq k$ descends,
with its bases, to a finitely generated subfield of $L/k$. Use a
smooth $k$-model of that field. A smooth projective compactification
with simple normal crossings boundary on the generic fiber spreads
after shrinking, by resolution and generic smoothness
\cite[\S10.1]{O}. The chosen
embedding gives a $k$-generic complex point, retained under every such
shrinking. In particular $L^+$ for algebraically closed $L$ is
generated up to algebraic closure over $L$ by the values of the
systems of \S\ref{sec:pg} at $L$-points. Indeed a comparison restricts
to subobjects and passes to quotients in bases over the two ground
fields. No assertion about a motivic interpretation of
\emph{arbitrary} Hodge subquotients is needed.

\section{Iteration over the constants}\label{sec:iter}
Consider a finite collection of the families of \S\ref{sec:pg} on a
common smooth $k$-base $S$, evaluated at $x\in S(\C)$. We allow
additional base coordinates on which the families do not depend.
After restricting to the smooth locus of the irreducible $k$-locus
of $x$ and shrinking there, we are in the setting already treated.
This restriction computes the same $\Delta_x(D)$ for $D$ killing $k$,
since $Dx$ is tangent to that locus. We can take products of bases
for several unrelated systems.

For an algebraically closed subfield $B\supseteq k$, denote by
$\fn_B(x)$ the complexified Lie algebra of the Zariski closure of
monodromy after restricting the systems to the smooth part of the
$B$-locus of $x$. We always use the base point $x$ itself. It lies
in this smooth part by genericity over $B$. Shrinking to a nonempty
open does not change the image since its fundamental group surjects
onto that of the smooth locus. Define
\[
 I_B(x)=\{\Delta_x(D):D\in\Der_B(\C,\C)\}.
\]
The same notation applies to joint systems with block entries.
For $B\subseteq B'$ one has $\fn_{B'}(x)\subseteq\fn_B(x)$ by
restriction to a smaller algebraic locus, using common smooth opens
through $x$. If $z$ is a second parameter point with coordinates in
$B'$, the $B'$-locus of $(x,z)$ is the product of the $B'$-locus of
$x$ with $\{z\}$. Therefore
\begin{equation}\label{eq:block}
 \fn_{B'}(x,z)=\{(u,0):u\in\fn_{B'}(x)\}
 \ \subseteq\ \fn_B(x,z)
\end{equation}
for the two systems pulled back by the two projections. All Lie
algebras refer to joint monodromy, so this assertion takes account
of any common constituents.

\begin{lemma}[Finite constraints]\label{lem:finite}
Suppose a prescribed value of $\Delta_x$ can be attained by a
derivation killing a base field and every given finite subset of a set
$A\subset\C$, with the derivation allowed to depend on the finite
subset. Then a single derivation attains it and kills the algebraic
closure of the field generated by the base and $A$.
\end{lemma}
\begin{proof}
Each entry of \eqref{eq:discrep} is a finite $\C$-linear combination
of values $D(b)$ with fixed $b\in\C$. The prescriptions define desired
values of a linear functional on the corresponding vectors in the
space of K\"ahler differentials over the base. Give $da$ value zero
for each $a\in A$. Any obstruction to linearity is a finite relation
and has been excluded. Extend the functional to the whole space by
a basis. The resulting derivation kills the algebraic closure by
separability.
\end{proof}

\begin{prop}[Iteration]\label{prop:iteration}
For $F=\F_j$, including $j=\infty$, and all the above systems,
\[
                      \fn_F(x)\ \subseteq\ I_{F^+}(x).
\]
\end{prop}
\begin{proof}
Start with $\fn_k(x)\subseteq I_k(x)$ from
Proposition~\ref{prop:generic}. Level causes no loss here. A lift to
the finite \'etale cover has tangent vector uniquely determined by
$Dx$, and its comparison is the pullback in compatible markings.

Assume $\fn_F(x)\subseteq I_F(x)$ for every system. Fix
$u\in\fn_F(x)$. Attach finitely many systems at points $z$ over $F$
as in Lemma~\ref{lem:generate} and the spreading argument. By
\eqref{eq:block} with $B=B'=F$, there is a derivation $D$ killing $F$
with $\Delta_{(x,z)}(D)=(u,0)$. The coordinates of $z$ are killed
by $D$. Hence $dc_z(Dz)=0$ and the zero block says $D(c(z))=0$.
Lemma~\ref{lem:finite} now imposes all such blocks and gives
$u\in I_{F^+}(x)$. Since $\fn_{F^+}(x)\subseteq\fn_F(x)$, the
induction hypothesis is available at the next level.

Finally every $u\in\fn_{\F_\infty}(x)$ lies in $\fn_{\F_j}(x)$ for
all finite $j$. Every finite subset of the union is contained in one
stage. Apply Lemma~\ref{lem:finite} once more. This proves the claim
for $\F_\infty$.
\end{proof}

\lead{Dimension bound on a generating system.}
If $K=F(x)$ and $V$ is the resulting joint motive over $K$, the
fixed-part theorem gives $\fn_F(x)=\Lie N_{K/F}(V)_\C$. We can include
a finite generating tuple of $K/F$ among the free base coordinates
even if the comparison uses fewer parameters. Each entry of
$\Delta_x(D)$ depends only on $D$ restricted to $F^+K(P_V)$ when $D$
kills $F^+$. Taking the dimension of this space of derivations into
$\C$ yields
\begin{equation}\label{eq:large}
 \trdeg_{F^+} F^+K(P_V)\ \ge\ \dim N_{K/F}(V).
\end{equation}

\section{Descent through the constants}\label{sec:down}
For $U\in\M(K)$ put $G_U=G_K(U)$, $N_U=N_{K/F}(U)$.
Exactness in \cite[Theorem~4.16]{BT} gives a quotient $G_F\to G_U/N_U$.
Choose a faithful finite-dimensional representation of $G_U/N_U$.
By Tannakian duality it determines an object $C_U\in\M(F)$ whose
base change is in $\ttg{U}$ and satisfies
\[
 G_F(C_U)=G_U/N_U .
\]
Indeed a representation of $G_U$ killed by $N_U$ pulls back to a
representation of $G_K$ factoring through $G_F$. Conversely the
constant objects in this category are killed by $N_U$. This constructs
a generator of all constants in $\ttg{U}$, including constants which
arise only after tensor operations.

Write $T_U$ for the torsor of tensor isomorphisms from Betti to de~Rham
on $\ttg{U}$ over $K$ \cite[Theorem~3.2]{DM}. It embeds in the
frame variety on $U$ because $U$ tensor-generates. Its point of actual
comparison has coordinate field $K(P_U)$. Take the fiber of
$T_U\to (T_{C_U})_K$ at the actual comparison of $C_U$, working
over $B=F^+K$. Denote this fiber by $T_U^{\rm rel}$. Translation by
the complex comparison point identifies it over $\C$ with $(N_U)_\C$.
In particular
\begin{equation}\label{eq:upper}
                \trdeg_{B}B(P_U)\le \dim N_U.
\end{equation}

\begin{lemma}[Relative loss]\label{lem:loss}
For $M\in\ttg{V}$ we have $B(P_M)\subseteq B(P_V)$ and
\[
 \trdeg_{B(P_M)}B(P_V)\le\dim N_V-\dim N_M .
\]
\end{lemma}
\begin{proof}
Restriction of comparisons gives a map $T_V\to T_M$ and the field
inclusion. The constants for $M$ are constants for $V$, so we obtain
a map of the relative fibers. Over $\C$ this is, after translation,
the surjection $N_V\to N_M$ obtained by taking images of the same
kernel in $G_K$. The fiber at the actual comparison of $M$ has
dimension $\dim N_V-\dim N_M$. The comparison of $V$ gives a
point on it over $B(P_V)$ with these matrix entries as coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Choose $V$ from Lemma~\ref{lem:generate} for $M$. Spread its smooth
affine generators as in \S\ref{sec:susp}, taking a model over $k$ for
the finitely many coefficients and including generators of $K/F$
among the base coordinates. Its $F$-locus is a model of $K/F$.
Equation~\eqref{eq:large} applies to $V$ even when $K$ is not
finitely generated over $k$. The tower law and Lemma~\ref{lem:loss}
give
\[
 \trdeg_{F^+}B(P_M)
 \ge \dim N_V-(\dim N_V-\dim N_M)=\dim N_M.
\]
The upper bound is \eqref{eq:upper} and the tower law. If $K\subseteq
F^+$, the comparison point has full dimension on $T_M^{\rm rel}$
over the algebraically closed field $F^+$. Its Zariski closure is
the component containing it, since the components of an algebraic
group in characteristic zero are irreducible and equidimensional.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:absolute}]
Take $F=k$. Since $K(P_M)$ contains $k(P_{C_M})$ and the latter
lies in $\F_1$, extending the coefficient field gives
\begin{align*}
 \trdeg_{\Q} K(P_M)
 &=\trdeg_{\Q}k(P_{C_M})+
   \trdeg_{k(P_{C_M})} K(P_M)\\
 &\ge \trdeg_{\Q}k(P_{C_M})+
      \trdeg_{\F_1}\F_1 K(P_M).
\end{align*}
Apply Theorem~\ref{thm:relative} and
$\dim G_M=\dim N_M+\dim G_k(C_M)$. Thus the dimension equality
over $k$ implies the generalized inequality for any $K/k$ of finite
type.

Now take an arbitrary embedded field $L$. Extending to $Lk$ preserves
the absolute transcendence degree and group dimension. For the latter
use the motivic Galois sequence for algebraic extensions
\cite[Theorem~9.1.16 and corrected \S9.5]{HMS},
\cite[Theorem~5.10 and \S10]{Kahn}. Both images contain the image
over $\ol L$ with finite index, since a profinite algebraic group
has finite image in a group of finite type. Over $Lk$ descend the
motive and bases to a field $K/k$ of finite type. This is possible by
the finite-diagram construction \cite[proof of Prop.~4.13]{BT}. Under extension
the group image can only shrink and the field generated by the base
and comparison can only grow. This proves the generalized inequality.
Conversely its specialization to $k$ gives equality by the usual
period torsor upper bound.
\end{proof}

\begin{cor}\label{cor:q}
Under the comparison input, the generalized numerical conjecture for
all mixed Nori motives is equivalent to its absolute dimension equality
over $\Q$, the assertion of \cite[Conjecture~21]{Ayoub} in this category.
\end{cor}
\begin{proof}
It remains to pass from $\Q$ to $k$. For an object over $k$ use
Lemma~\ref{lem:generate}. Define the generators over a common number
field, and view those varieties as $\Q$-schemes by composition with
the finite structural map. Over $k$ their cohomologies are sums over
the embeddings, including our chosen generators as summands.
Let $W$ be the resulting sum over $\Q$ with twists. The equality for
$W$ passes to $W_k$ by the algebraic base-change argument above.
For any object it generates, restriction of full comparison torsors
has fiber dimension the difference of full group dimensions, as in
Lemma~\ref{lem:loss} before fixing constants. The tower law gives
equality for that object.
\end{proof}

\lead{What remains over the algebraic numbers.}
The period orbit theorem \cite[Theorem~7.3]{Orbit} gives a lower bound
by a connected dyadic group for the systems it treats. To obtain the
full absolute assertion by that route one needs a matching motivic
dimension. For a general mixed motive this is a substantive further
step. Proving a rank bound by geometric monodromy gives no positive
rank on a constant system. Likewise a numerical dimension equality
over a relative torsor does not present an algebra of exponential
integrals by elementary operations.

\newpage
\subsection*{Selecting periods while enlarging the coefficient field}
Under the comparison input we can test Lie algebra directions on
individual entries. Assume $K\subseteq F^+$, put $G=G_K(M)$,
$N=N_{K/F}(M)$, $U=R_u(G^\circ)$, and let $V_1,\ldots,V_b$ be
motives over $K$ for which the unipotent radicals of the connected
groups are commutative. Let $B=F^+(P_{V_1},\ldots,P_{V_b})$.

\begin{cor}\label{cor:bracket}
Suppose $f_1,\ldots,f_s$ are rational functions over $K$ on $T_M$,
regular at the comparison point. If their derivatives along the
right action of
\[
 \mathfrak b=[\Lie R_u(N^\circ),\Lie U]_\C
\]
have rank $s$ at this point, then their values are algebraically
independent over $B$. This holds also over the algebraic closure of
the union obtained from all finite such lists.
\end{cor}
\begin{proof}
Use $W=M\oplus\bigoplus_i V_i$. The maps $G_K(W)^\circ\to G^\circ$
and $N_{K/F}(W)^\circ\to N^\circ$ are surjective. The unipotent
radical maps onto that of the quotient in characteristic zero,
since its image is normal unipotent and the remaining quotient
is reductive. The radical of the connected normal subgroup
$N_{K/F}(W)^\circ$ is characteristic in it, hence contained in the
radical of $G_K(W)^\circ$. Thus lift the two inputs of each bracket
to the respective radicals for $W$. Their bracket lies in the
relative Lie algebra by normality. It maps to zero on every $V_i$
by commutativity. This gives lifts of all the desired directions.

By Theorem~\ref{thm:relative} the point for $W$ is generic on its
relative component over $F^+$. In particular the tangent directions
just constructed give derivations at that point on the field
$F^+(P_W)$ into $\C$ which kill $B$. Their evaluations on the
$f_i$ have rank $s$. The differentials are independent over $B$,
proving the assertion in characteristic zero. Any polynomial relation
uses finitely many coefficients, and an algebraic extension does not
change transcendence degree.
\end{proof}

The test requires that the first input of the bracket be geometric. For example it
suffices to exhibit a unipotent translation in the absolute radical
coming from an actual loop in the parameter space. Indeed
$N^\circ\cap U=R_u(N^\circ)$ by normality and connectedness of
unipotent groups in characteristic zero. An abstract bracket in the
absolute Lie algebra alone would not give this conclusion.

\section{The exact differential statement}\label{sec:exact}
OpenAI's Lean specification \cite{OF} formulates a discrepancy
equality with the fiber Mumford--Tate Lie algebra. Here we fix
the periods of constant motives and identify the image with geometric
monodromy. This gives a second descent argument. We continue to assume the
comparison input.

\begin{prop}\label{prop:eq}
For the systems of \S\ref{sec:iter} one has
\[
                         I_{F^+}(x)=\fn_F(x).
\]
Let $S'$ be a smooth open of the $F$-locus of $x$, and use algebraic
frames there. Let $W'$ be the $F^+$-locus of $(x,c(x))$ in the
corresponding frame space. Write $\mathcal G$ for the local graph of
the marked comparison on $S'$. Then the intersection germ at $p$ is
smooth and
\[
 \trdeg_{F^+}F^+(x,c(x))
    =\dim \fn_F(x)+\dim_p (W'_\C\cap\mathcal G).
\]
\end{prop}
\begin{proof}
Only the reverse inclusion of spaces needs proof. Let $N$ be algebraic
monodromy on $S'$ including all components. Choose a rational line
$\ell$ in a mixed tensor construction whose stabilizer is $N$.
The projective section $\beta(y)=c(y)\ell$ is single valued by
monodromy. It is algebraic over $\C$ by regular singular
Riemann--Hilbert \cite[II, Theorem~5.9]{DE}. Indeed the invariant
line gives a rank-one flat subbundle, and both this bundle and its
inclusion algebraize. Work on an $F$-open trivializing the de~Rham
bundles and containing $x$.

The graph of $\beta$ is defined over $F^+$. To see this, at any
$F$-point in the open, comparison in the chosen bases has coefficients
in $F^+$ by definition, with any marking. Such points are analytically
dense by smoothness and \'etale coordinates. Hence the algebraic graph
has a Zariski dense set of $F^+$-points. On each affine chart,
decompose the coefficients of a vanishing polynomial over a linearly
independent set over $F^+$ as in Proposition~\ref{prop:generic}. Each
coefficient polynomial vanishes on the graph. The ideal thus descends.
The projection to the base is an isomorphism after extension to $\C$,
so is an isomorphism over $F^+$ by faithfully flat descent. This last
step ensures regularity at $x$ even when $x$ is special over $F^+$.

For $D$ killing $F^+$ the two derivatives of $\beta$ agree at $x$.
In a projective chart take the differential of the orbit map
$\sigma\mapsto\sigma\ell$ at $c(x)$. Its kernel contains
$D(c(x))-dc_x(Dx)$ and equals $c(x)\Lie(N)_\C$. This gives the
reverse inclusion. Proposition~\ref{prop:iteration} gives equality.

As before $p$ is a smooth generic point of its own $F^+$-locus,
and the image of $\Omega$ on its tangent space is $I_{F^+}(x)$.
The form in these coordinates is algebraic over $F$, since it is
the restriction of the original connection form. Its rank on $W'$
is maximal at $p$ and constant near it. Apply the holomorphic
constant-rank theorem to $\Phi|_{W'}$. Its identity fiber is precisely
the stated intersection germ. This proves the formula.
\end{proof}

\begin{prop}[Descent by derivations]\label{prop:proj}
For $K/F$ finitely generated and $M\in\M(K)$ there is a canonical
surjection of complex vector spaces
\[
 \Der_{F^+}(\C,\C)\longrightarrow\Lie N_{K/F}(M)_\C
\]
which factors through restriction to $F^+K(P_M)$. On a generating
system it is the discrepancy in \eqref{eq:discrep}. This gives
another proof of the lower bound in Theorem~\ref{thm:relative}.
\end{prop}
\begin{proof}
Choose $V$ as in the proof of Theorem~\ref{thm:relative}. Apply
Proposition~\ref{prop:eq}, then the differential of the quotient
$N_{K/F}(V)\to N_{K/F}(M)$. It is onto in characteristic zero.
The answer is independent of $V$. For two choices take their joint
system with all the base coordinates on a common model of $K/F$.
The discrepancy projects to each block and the two compositions
on monodromy agree by functoriality. Changing a de~Rham basis over
$K$ cancels as in \eqref{eq:discrep}, since a basis change spreads
to a rational matrix on the $F$-model. A rational Betti basis change
just expresses the same endomorphism in new coordinates.

For the factorization it suffices to test $D$ killing $F^+K(P_M)$.
In particular $Dx=0$, so on the generating system
$D(c_V)=c_V u$ with $u=\Delta_x(D)$ in the monodromy Lie algebra.
The tensor rule gives $D(c_{\T(V)})=c_{\T(V)}\,d\T(u)$ for every
mixed tensor construction $\T$, using $-u^t$ on a dual. Restrict to
a subobject and pass to a quotient giving $M$. The Betti maps are
rational and the de~Rham maps are over $K$, so their derivatives
vanish. The result is $D(c_M)=c_M u_M$ with $u_M$ the image of $u$.
Since $D(c_M)=0$, also $u_M=0$. The map therefore factors through
the space of restrictions, of dimension at most
$\trdeg_{F^+}F^+K(P_M)$. This dimension estimate proves the claimed inequality.
\end{proof}

This second proof uses comparison on smooth generators and
differentiates the subquotient maps only on derivations killing
$K$. Thus it does not require a compatibility assertion for an
arbitrary choice of splitting while the base moves.

\newpage
\section{A quintic threefold}\label{sec:quintic}
The next example uses the full family of quintics. Its parameters
are specified ordinary periods. Put $T=2\pi i$.

\begin{lemma}\label{lem:logs}
Under the comparison input, the numbers $T,\log p_1,\ldots,\log p_s$
are algebraically independent for distinct rational primes $p_i$,
using real logarithms.
\end{lemma}
\begin{proof}
This also follows from the absolute Schanuel bound. To see it from
the present input alone, take the Kummer structures
$H^1(\G_m,\{1,p_i\})(1)$. They are extensions of $\Q(0)$ by
$\Q(1)$. Before twisting, the de~Rham-to-Betti matrix is
\[
 A_i=\begin{pmatrix}1&\log p_i\\0&T\end{pmatrix},
\]
using a path from $1$ to $p_i$, a positive loop, an endpoint class
with integral $1$ on the path, and $dt/t$. The Hodge line of the
twisted object in filtration degree zero is generated in Betti
coordinates by $(\log p_i/T,1)$. Pulling the direct sum of the
extensions back by the diagonal on the quotients and pushing out
by $(m_i)$ on the kernels gives a split rational Hodge extension
exactly when $\sum m_i\log p_i\in\Q T$. For rational $m_i$ this
forces every $m_i=0$ by reality and unique factorization.

The joint Mumford--Tate group with the Tate line maps onto $\G_m$
and its kernel acts by an additive subgroup of $\G_a^s$. If the kernel
were proper, a rational linear form killing it would give a nonzero
combination of the extensions on which the group acted through a
torus. That representation would split, a contradiction. Thus the
group has dimension $s+1$.

For each pair use \eqref{eq:susp} with a single smooth divisor
$\{1,p_i\}$, so the suspension already has top degree two. The
displayed structure is a summand up to twist. Use
Proposition~\ref{prop:generic} over a point for the sum of suspensions
with a Tate line. The projection onto the Mumford--Tate group of the
summands is surjective by tensor generation. The discrepancy projects
as well, since the two basis maps defining a summand have rational
Betti and $k$-valued de~Rham entries and the base is a point. This
gives the lower bound $s+1$ on the transcendence degree of the displayed
entries.
\end{proof}

\begin{prop}\label{prop:quintic}
Let $m_0,\ldots,m_{125}$ be all degree-five monomials in five
variables, in any fixed order. Use the first $125$ primes and put
\[
 K=k(\log p_1,\ldots,\log p_{125}),\qquad
 X:\quad m_0+\sum_{i=1}^{125}(\log p_i)m_i=0
       \quad\text{in }\PP^4_K .
\]
Assume the comparison input. Then $X$ is smooth and for
$M=H^3(X)$,
\[
 \trdeg_{\F_1}\F_1(P_M)=20\,910,\qquad
 \trdeg_{\Q}K(P_M)=21\,036,\qquad
 \dim G_K(M)=20\,911.
\]
Its base change to $\ol K$ lies outside the tensor category generated
by $1$-motives.
\end{prop}
\begin{proof}
The coefficient point is generic in the affine chart of the full
projective parameter space by Lemma~\ref{lem:logs}. Smooth quintics form
a nonempty open, so it belongs to that open. By adjunction $K_X$ is
trivial and $h^{3,0}=1$. With $H$ the hyperplane class, the total
Chern class is $(1+H)^5/(1+5H)$, so $c_3=-40H^3$. The Euler
characteristic is $-200$. Weak Lefschetz and Poincar\'e duality give
$b_3=204$ and no ambient middle cohomology.

By Beauville \cite[Th\'eor\`eme~4(ii)]{Beau}, the integral monodromy
preserves a quadratic refinement modulo two and has finite index in
the symplectic group. Its Zariski closure is all of $\Sp_{204}$.
For instance finite index supplies powers of all integral
symplectic transvections, hence their one-parameter subgroups in
the closure. The rank-one symmetric tensors giving their infinitesimal
directions span the symplectic Lie algebra. Passing to the affine chart
does not change the closure.

Since $K\subseteq\F_1$, Theorem~\ref{thm:relative} gives
$102(2\cdot102+1)=20\,910$ over $\F_1$. Polarization is a motivic
pairing onto $\Q(-3)$, so $G_K(M)\subseteq\GSp_{204}$ and it maps
onto the multiplier torus. It contains the full symplectic group
by monodromy, giving dimension $20\,911$. The comparison of the
Tate quotient gives $T^3$ up to a scalar in $K$ and possible
inversion. Hence $K(T^3)\subseteq K(P_M)$ has degree of
transcendence $126$ by Lemma~\ref{lem:logs}. Adding the relative
lower bound gives $21\,036$, matching the absolute upper bound
$125+20\,911$ from the full torsor.

If $M_{\ol K}$ were generated by $1$-motives, its Mumford--Tate
group would be $\GSp_{204}$ by algebraic base change and
\cite[Theorem~1.2.1]{Andre}. In that case its Lie algebra, as a
Hodge structure, would contain
$\mathfrak{sp}_{204}\simeq\Sym^2 H^3(X)(3)$ and therefore a
nonzero $(3,-3)$ piece. Yet for any finite sum $U$ of $1$-motives
the Hodge indices of $U$ belong to $\{-1,0\}$ in the homological
convention. Its Mumford--Tate Lie algebra is a substructure of
$\End(U)$, whose indices lie between $-1$ and $1$. The Lie algebra
for an object tensor-generated by $U$ is a quotient of that Lie
algebra, compatibly with the Hodge structures. This is impossible.
\end{proof}

\lead{An independent set of the claimed size.}
Use symplectic bases for the two pairings and work over $\F_1$. A
fixed similitude over $\F_1$ normalizes the comparison matrix into
$\Sp_{204}$, since $T$ belongs to $\F_1$. Its point is generic there
by dimension. If its blocks are $A,B,C,D$ of size $102$, then $A$
is invertible and $CA^{-1}$ and $A^{-1}B$ are symmetric. The
factorization
\[
 \begin{pmatrix}I&0\\CA^{-1}&I\end{pmatrix}
 \begin{pmatrix}A&0\\0&A^{-t}\end{pmatrix}
 \begin{pmatrix}I&A^{-1}B\\0&I\end{pmatrix}
\]
recovers the matrix. All entries of $A$ and the upper triangles
of the two symmetric blocks give $102^2+2\binom{103}{2}=20\,910$
explicit independent rational functions of its entries.

\paragraph{Provenance and verification.}
OpenAI Codex was used extensively for the mathematical arguments,
writing, source checks and audit. Lean~4 with Mathlib checked
selected algebraic reductions. Exact rational computations checked
the quintic dimension count and examples of the block factorization.
These checks do not constitute a formalization of the proof or a
verification of the external comparison theorem. OpenAI source
links refer to the public revision \texttt{0a7d702ba75d}.
\end{document}